\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem*{definition}{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\dd}{\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\one}{\mathbf 1}
\newcommand{\bZ}{\mathbb Z}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Reflection Positivity of Gauge Heat Traces and the Spectrum of Return Times},pdfsubject={Duration measures, determinant kernels and induced gauge and curvature responses},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Reflection Positivity of Gauge Heat Traces\\[.14em] and the Spectrum of Return Times}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\erfc}{\operatorname{erfc}}
\newcommand{\cR}{\mathcal R}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cP}{\mathcal P}
\newcommand{\cB}{\mathcal B}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
Which positive mixtures of connection heat traces give a reflection-positive exponential weight? We answer this question for tangential connections in one fixed generator on rectangular four-tori. It suffices to test arbitrarily small profiles at one constant background per geometry along a sequence of expanding time circles and shrinking spatial tori. The duration density, after multiplication by the duration and the survival probability, must be a sum of decaying exponentials. The representing measure is purely atomic and each atom satisfies a sharp lower bound determined by the charge multiplicities. The mixed Hessian alone permits continuous spectra. For fixed spatial period we classify the corresponding measures after summing transverse modes. Distinct masses can then combine, and even a finite duration measure can pass the full test. We prove necessity by separating the first variations of two-endpoint boundary matrices simultaneously in mass, momentum and charge. Without a Laplace assumption, positivity of the Hessian on even one torus imposes a sharp lower bound of order $t^{5/2}$ on the cumulative weight at short times. For a common law across tori we derive the minimum logarithmic gauge response and explain why the same positivity test leaves the scalar-curvature response undetermined.
\end{abstract}


\section{Introduction}

A charged particle returns to its starting point after diffusion time $t$. The trace of parallel transport records what has happened to its internal state. A choice of how often to count paths of different durations produces a functional of a connection. There are two natural questions. Which choices are compatible with reflection positivity? How much do those choices determine about the response to a change of metric?

The two questions interact at short times. In four dimensions the difference of a scalar and a normalized connection heat trace has a finite limit proportional to the integrated squared curvature of the connection. A finite sampling measure would therefore be convenient. We show that full positivity along the sequence of Theorem~\ref{thm:all} requires an infinite sampling measure whenever there is a nonzero response. Its minimum divergence has an explicit coefficient. A change of the scalar reference still leaves a free parameter in the curvature term.

\subsection{The test}

Let $M_{T,L}=(\R/2T\bZ)\times(\R/L\bZ)^3$ have its flat metric. Write $x$ for the first coordinate, $z$ for the spatial coordinates and $\theta x=-x$. Fix an $r\times r$ Hermitian matrix $J\ne0$ and $m>0$. For half profiles $f,g\in\cP_T=C_c^\infty((0,T),\R)$, extended by zero, put
\begin{equation}\label{eq:profile}
 A=\ii J[h+f(x)+g(-x)]\,\dd z^1,\qquad
 Z(f,g;t)=r^{-1}\Tr_{\C}\exp(-tD_A^*D_A),\qquad D_A=\dd+A .
\end{equation}
Here $h\in\R$ is constant. The trace includes the spatial and time variables, with no division by volume. The two halves agree near both cuts. The tangential component in \eqref{eq:profile} is even under pullback by the reflection, apart from composition of its coefficient with $\theta$.

Let $\eta$ be a positive Borel measure on $(0,\infty)$, possibly zero. We assume throughout that
\begin{equation}\label{eq:budget}
 \int_0^\infty t^3e^{-ut}\,\dd\eta(t)<\infty\quad (u>0),
 \qquad \dd\gamma(t)=e^{-m^2t}\,\dd\eta(t).
\end{equation}
The duration measure is the same in all experiments. Define
\begin{align}
 \delta Z(f,g;t)&= Z(f,g;t)-Z(f,0;t)-Z(0,g;t)+Z(0,0;t),\nonumber\\
 \mathcal W(f,g)&=\exp\left(\int_0^\infty\delta Z(f,g;t)\,\dd\gamma(t)\right).
 \label{eq:kernel}
\end{align}
At finite cutoffs this normalization acts on every reflected matrix by positive diagonal congruence. In general the integral of the difference exists even when the four separate integrals diverge. Any sum of separate half functionals cancels. This includes local counterterms on these backgrounds and every profile-independent scalar term.

\begin{definition}
Reflection positivity on the profiles means that $[\mathcal W(f_i,f_j)]_{i,j=1}^N$ is positive semidefinite for every finite list. We say that it holds \emph{near zero} if in every finite-dimensional real subspace of $\cP_T$ it holds on some neighborhood of zero. The neighborhood can depend on the subspace and on $T,L,h$. The \emph{second-order test} asks only for positivity of the bilinear form
\begin{equation}\label{eq:H}
 \mathcal H(f,g)=
 \left.\partial_s\partial_v\log\mathcal W(sf,vg)\right|_{s=v=0}.
\end{equation}
\end{definition}

Positivity near zero implies the second-order test. Include the zero profile and take its Schur complement, using $\mathcal W(f,0)=1$. Scale the other profiles by $\epsilon$, divide the resulting matrix by $\epsilon^2$ and let $\epsilon\to0$.

\subsection{Main results}

Write $\mathcal A$ for the set of \emph{nonzero absolute} eigenvalues of $J$ and $n_a$ for the multiplicity of $a$ in $|J|$. Zero charges affect the normalization $r$. Define
\begin{equation}\label{eq:w}
 w_*=\max_{a\in\mathcal A}\frac{r}{2n_a}.
\end{equation}
We call a measure in \eqref{eq:budget} a member of the \emph{Laplace class} if
\begin{equation}\label{eq:lap}
 t\,\dd\gamma(t)=k(t)\,\dd t,\qquad
 k(t)=\int_{[m^2,\infty)}e^{-bt}\,\dd\rho(b),\qquad
 \rho\ge0,\quad \int b^{-3}\,\dd\rho(b)<\infty .
\end{equation}
The representing measure is unique. Its argument $b$ has the units of a squared mass. Atoms in $\rho$ and atoms in the duration variable $t$ play very different roles.

\begin{theorem}[Classification over rectangular tori]\label{thm:all}
Under \eqref{eq:budget} the following statements are equivalent.
\begin{enumerate}
\item For some sequence $T_j\to\infty$, $L_j\to0$, reflection positivity holds near zero at $(T_j,L_j,h_j)$ for one real $h_j$ at each $j$.
\item Reflection positivity holds for every $T,L>0$, every $h\in\R$ and all half profiles.
\item Equation \eqref{eq:lap} holds with
\begin{equation}\label{eq:atoms}
 \rho=\sum_j w_j\delta_{b_j},\qquad
 b_j\ge m^2\ \text{distinct},\qquad w_j\ge w_* .
\end{equation}
The sum may be empty. In the infinite case $\sum_j w_j b_j^{-3}<\infty$.
\end{enumerate}
\end{theorem}

Thus a single charged line admits the density $e^{-(b-m^2)t}\dd t/(2t)$, whereas every strictly smaller positive multiple of that density fails the full test. The classification depends on the normalization of the complex trace in \eqref{eq:profile}. The real dimension two responsible for the threshold comes from the two ends of the half circle.

At one geometry write $\Lambda_L=(2\pi/L)\bZ$ and $\Theta_L(t)=\sum_{p\in\Lambda_L^2}e^{-|p|^2t}$. We can use a weaker assumption than \eqref{eq:lap}, namely that the duration law \emph{after summing transverse modes} has the representation
\begin{equation}\label{eq:effective}
 t\Theta_L(t)\,\dd\gamma(t)=\left(\int_{[m^2,\infty)}e^{-Bt}\,\dd\rho_L(B)\right)\dd t,
 \qquad \rho_L\ge0,\quad\int B^{-4}\,\dd\rho_L(B)<\infty.
\end{equation}
Under \eqref{eq:lap} this holds automatically with
\begin{equation}\label{eq:transverse}
 \rho_L=\sum_{p\in\Lambda_L^2}(\tau_{|p|^2})_\#\rho,\qquad
 \tau_u(b)=b+u .
\end{equation}
The subscript $\#$ denotes pushforward, with each transverse momentum counted separately. The moment in \eqref{eq:effective} follows by integrating $t^3$ against the Laplace density there. Indeed $t\Theta_L(t)\to L^2/(4\pi)$ at zero by Gaussian summation and $\Theta_L(t)\to1$ at infinity, so $\int t^4\Theta_L(t)e^{-m^2t}\dd\eta(t)<\infty$ by \eqref{eq:budget}.

\begin{theorem}[One torus with a transverse spectral representation]\label{thm:one}
Fix any $T,L>0$ and $h\in\R$. Assume \eqref{eq:effective} for this $L$. Reflection positivity near zero is equivalent to positivity for all profiles. It holds exactly when $\rho_L$ is purely atomic and each of its atoms has mass at least $w_*$. In the special case \eqref{eq:lap}, only the transverse shifts in \eqref{eq:transverse} can combine weights of distinct spectral points in this criterion.
\end{theorem}

\begin{theorem}[Fixed spatial period]\label{thm:period}
Fix $L>0$. Under \eqref{eq:budget} the following are equivalent.
\begin{enumerate}
\item Reflection positivity holds near zero along some sequence $T_j\to\infty$ at this $L$, with one real background $h_j$ at each $j$.
\item Reflection positivity holds at this $L$ for all $T>0$, all $h$ and all profiles.
\item Equation \eqref{eq:effective} holds with $\rho_L$ purely atomic and every atom of mass at least $w_*$.
\end{enumerate}
\end{theorem}

\begin{theorem}[One torus without a spectral assumption]\label{thm:short}
Under \eqref{eq:budget}, if $\eta\ne0$ and the second-order test holds at one fixed $(T,L,h)$, then
\begin{equation}\label{eq:liminf}
 \liminf_{t\downarrow0}\frac{\eta((0,t])}{t^{5/2}}>0 .
\end{equation}
The exponent is sharp for this test, even among finite measures. In particular, no nonzero law with a positive lower cutoff passes on any torus.
\end{theorem}

We prove Theorem~\ref{thm:short} first. Theorem~\ref{thm:all} then follows from a zero-background spectral argument and Theorem~\ref{thm:one}. The latter is the main inverse problem. At each spectral point a pair of endpoints gives a real symmetric $2\times2$ matrix. One and the same scalar function $f$ changes all these matrices. Applying a determinant criterion to each matrix separately requires proof that one can test them independently. Section~\ref{sec:period} then proves Theorem~\ref{thm:period} by removing a longitudinal heat sum and determining the sign of the resulting spectral measure.

\subsection{Relation to earlier work}

Osterwalder--Schrader positivity concerns Euclidean correlation functions \cite{OS}. Reflection positivity for gauge measures also has formulations in terms of algebras on the two halves \cite{JJ}. Here the variables are prescribed backgrounds. We test a kernel pointwise on a particular family. A positive integral over dynamical connections, a reflection-positive metric measure and reconstruction of a Lorentzian field theory are separate problems.

The open-path and return interpretation comes from \cite[Eq.~(15.2)]{survey}, \cite{supp} and \cite[Vol.~5, \S\S1314--1317]{RD}. The starting result is \cite[Thm.~1317.1]{RD}. It identifies complete monotonicity in \eqref{eq:lap} from the mixed Hessian on varying tori and varying constant connections. We give the argument in Section~\ref{sec:spectrum} and obtain the same necessary representation from full positivity at $h=0$ alone. The graph obstruction of \cite[\S1316]{RD} uses a larger class of backgrounds. Its conclusion does not apply to this restricted family. The common-metric and gravitational inverse problems in \cite{series} concern different data and do not enter the proofs.

Positive Hankel kernels and their Laplace representations are classical \cite{JNO}. Determinant powers on real positive definite matrices have a known admissible set \cite{Sra,SS}. Particularly close work is Le Jan's study of reflection positivity for loop-soup occupation fields \cite{LJbook,LJ}. The local determinant test in \cite[Prop.~3.2]{LJ} and the use of dense variations and Taylor corrections in \cite[\S6.2]{LJ} are direct precedents for our argument. We give the rank-two calculation explicitly. Our additional step is simultaneous separation in a measure space of masses with all longitudinal modes and all charges, using only the connection in \eqref{eq:profile}. This yields a constraint on the mass of \emph{every measurable spectral subset}. It also identifies precisely which degeneracies survive at fixed geometry.

Covariant path identities and loop representations of determinants provide related constructions \cite{KL,PS}. We use an elementary mixed-derivative form of determinant gluing, in the spirit of \cite{BFK}. Loss of reflection positivity under regularization occurs in other models \cite{Jaffe,BDFLL}. The sharp cumulative bound \eqref{eq:liminf} concerns the duration law in a heat-trace exponential. The last part of the paper connects this classification to the curvature ambiguity in \cite{supp}.

\section{The mixed heat kernel}\label{sec:mixed}

Write $p_t^T(d)$ for the free heat kernel on the circle of length $2T$ relative to Lebesgue measure. For $0<d<2T$ define
\begin{align}
 C_t^T(d)&=\int_0^t p_s^T(d)p_{t-s}^T(d)\,\dd s,\label{eq:C}\\
 W_{L,h}(t)&=\frac{4t}{r}e^{-m^2t}
  \sum_q\sum_{k\in\Lambda_L^3}
 q^2(k_1+qh)^2
 e^{-t[(k_1+qh)^2+|k_\perp|^2]}.\label{eq:W}
\end{align}
Here $q$ runs over eigenvalues of $J$ with multiplicity and $k=(k_1,k_\perp)$. In particular $W_{L,h}(t)>0$ for $t>0$.

\begin{lemma}[Separation of the supports]\label{lem:dom}
The exponent in \eqref{eq:kernel} converges absolutely and is real analytic on every finite-dimensional space of profile pairs. Its mixed Hessian at zero has kernel
\begin{equation}\label{eq:K}
 K(x+y),\qquad K(d)=\int_0^\infty W_{L,h}(t)C_t^T(d)\,\dd\eta(t).
\end{equation}
For fixed compactly supported profiles on $(0,\infty)$, as $T\to\infty$ and $L\to0$, the exponent and all its amplitude derivatives converge to those obtained by retaining the spatial zero mode and using the line in time. The line exponent is defined by integrating the mixed derivative \eqref{eq:duhamel} over the amplitude rectangle, so no separate trace on the line is needed.
\end{lemma}

\begin{proof}
Diagonalize $J$ and use spatial Fourier modes. With amplitudes $s,v$ the scalar time operators are $-\partial_x^2+V$ with
\[
 V(x)=(k_1+q(h+sf(x)+vg(-x)))^2+|k_\perp|^2 .
\]
There is no derivative of $f$ or $g$ because the connection is tangential. Write $P_t$ for the heat kernel with this potential. With $V_s=\partial_s V$ and $V_v=\partial_v V$, the mixed derivative of the mode trace equals
\begin{equation}\label{eq:duhamel}
 t\int_0^T\!\!\int_0^T V_s(x)V_v(-y)
 \int_0^t P_u(x,-y)P_{t-u}(-y,x)\,\dd u\,\dd x\,\dd y .
\end{equation}
Indeed cyclicity gives $-t\Tr(V_s e^{-t(-\partial^2+V)})$ for the first derivative. Differentiate the semigroup and use $V_{sv}=0$. At zero amplitudes the potential is constant, giving \eqref{eq:K} after summation. Integrating \eqref{eq:duhamel} over the amplitude rectangle gives the four-term difference.

For bounded real amplitudes with a small complex neighborhood, $\Re V\ge-m^2/2$ and, at large $|k|$, $\Re V\ge |k|^2/4$. The Brownian bridge formula bounds $|P_u|$ by the free heat kernel times the corresponding exponential. At points separated by at least $d_0>0$, periodization gives
\[
 p_u^T\le C u^{-1/2}e^{-d_0^2/(8u)}\quad(0<u\le1),
 \qquad p_u^T\le C\quad(u\ge1),
\]
uniformly for $T$ bounded below. The two insertions cost at most $C(1+|k|)^2$ together on supports of bounded length. For $L$ bounded above, the large-mode Gaussian sum with this factor is $O(1+t^{-5/2})$ for $t\le1$ and bounded for $t\ge1$. Including $e^{-m^2t}$ gives a bound $Ct^{-N}e^{-c/t}$ at zero and $C(1+t)^N e^{-m^2t/2}$ at infinity. Both are integrable by \eqref{eq:budget}. The bounds hold on the amplitude rectangle and a smaller complex neighborhood. The bounded-potential expansion of each mode is holomorphic there, so the assertion extends to derivatives by Cauchy's formula.

In the limit the nonzero spatial modes disappear by the Gaussian estimate and the diverging lattice spacing. For the remaining mode remove the constant part of $V$. The bounded-potential Duhamel series converges term by term to the line series since the intermediate insertions have fixed compact support. At fixed $t$ the absolute bound on term $j$ is $p_t^T(x+y)(t\|V\|_\infty)^j/j!$ for the remaining potential. Domination then gives convergence in \eqref{eq:duhamel}, since the two supports stay separated across both cuts.
\end{proof}

\begin{lemma}[Local tests and derivatives]\label{lem:germ}
At fixed $T,L$, positivity near zero at one $h$ implies positivity for all smooth profiles at every real $h$. On an open set of positivity, applying finite linear combinations of directional derivatives in the two slots with matching lists of operators gives positive semidefinite matrices.
\end{lemma}

\begin{proof}
Finite differences followed by limits prove the derivative assertion. For a finite list consider the array with entries $\partial_s^p\partial_v^q\mathcal W(sf_i,vf_j)|_{s=v=t}$, indexed by $(i,p),(j,q)$ with $p,q\ge0$. The set of real $t$ where every finite principal subarray is positive semidefinite is closed and contains a neighborhood of zero. At any such point joint Taylor expansion with equal finite truncations in both slots gives positive kernels for the list with independent arguments near $t$, allowing arbitrary repetitions of each index by taking linear combinations of the same derivative rows. The series converge absolutely on a common neighborhood by Lemma~\ref{lem:dom}. Taking limits and then finite differences shows that the set is open. At $t=1$ the order-zero block gives positivity for all profiles at the original $h$.

To change $h$ to $h'$, choose $b_n\in\cP_T$ bounded uniformly, tending pointwise in the interior to $h'-h$ and equal to it outside shrinking endpoint collars. For the kernel at $h$, form
\[
 \frac{\mathcal W(b_n+f,b_n+g)\mathcal W(b_n,b_n)}
      {\mathcal W(b_n+f,b_n)\mathcal W(b_n,b_n+g)}.
\]
This is positive by diagonal congruence. Its log uses the mixed heat difference on the background $h+b_n(x)+b_n(-x)$. In \eqref{eq:duhamel} the insertions are supported on the original, separated supports of $f,g$, independently of $n$. For each fixed mode the bounded potentials converge almost everywhere to those for $h'$. The bounded-potential heat series converges by dominated convergence in its spatial variables, with the same factorial bound as in Lemma~\ref{lem:dom}. The mode and duration bounds there depend on the sup bound of the background and the separation of the insertions. Thus the displayed kernel tends to the kernel at $h'$. This change is made separately on each torus and needs no uniform bound across geometries.
\end{proof}

For $z=\mu^2>0$ the convolution in duration gives the square of the free resolvent,
\begin{equation}\label{eq:G}
 \int_0^\infty e^{-zt} C_t^T(d)\,\dd t=G_\mu^T(d)^2,\qquad
 G_\mu^T(d)=\frac{e^{-\mu d}+e^{-\mu(2T-d)}}{2\mu(1-e^{-2\mu T})}.
\end{equation}
Periodizing $e^{-\mu|d|}/(2\mu)$ gives this formula. On the line it yields
\begin{equation}\label{eq:line}
 C_t^\infty(d)=\tfrac14\erfc(d/\sqrt t),\qquad
 \erfc(v)=\frac{2}{\sqrt\pi}\int_v^\infty e^{-w^2}\,\dd w .
\end{equation}
Indeed the Laplace transform in $t$ of $\erfc(d/\sqrt t)$ is $e^{-2d\sqrt z}/z$, by differentiation in $d$ and evaluation at zero.

\section{A sharp short-time obstruction on one torus}\label{sec:short}

Fix $T,L,h$ and abbreviate $W_{L,h}$ to $W$ and $C_t^T$ to $C_t$. We allow duration measures without densities.

\begin{lemma}[Right derivatives at the cut]\label{lem:cut}
For $0\le d\le T$, with right derivatives at zero,
\begin{align}
 C'_t(d)&=\frac1{2\sqrt{\pi t}}\sum_{j\ge0}(j+1)
 \left[e^{-((j+2)T-d)^2/t}-e^{-(jT+d)^2/t}\right],\label{eq:Cprime}\\
 C'''_t(0+)&=-4\,\partial_t p_t^T(0)>0 .\label{eq:sign}
\end{align}
For $i=1,2,3$ one has $\sup_{[0,T]}|C_t^{(i)}|=O(t^{-i/2})$ as $t\downarrow0$. Further,
\begin{equation}\label{eq:Wasym}
 W(t)\sim c_L t^{-3/2},\qquad
 c_L=\frac{2\pi^{3/2}}{r}\left(\frac{L}{2\pi}\right)^3\tr J^2>0 .
\end{equation}
\end{lemma}

\begin{proof}
Expand $(1-e^{-2\mu T})^{-2}$ in \eqref{eq:G} and invert the three numerator terms using \eqref{eq:line}. The middle term is constant in $d$. The two others give \eqref{eq:Cprime}, with locally uniform convergence of their derivatives for $t>0$. At $d=0$ the sum telescopes to $C'_t(0+)=-p_t^T(0)$. Each Gaussian including its prefactor satisfies $\partial_d^2=4\partial_t$ in the sense of equality of these derivatives. Now
\[
 p_t^T(0)=(2T)^{-1}\sum_{n\in\bZ}e^{-\pi^2 n^2t/T^2}
\]
has strictly negative derivative. This proves \eqref{eq:sign}. The unshifted Gaussian gives the short-time bounds, with exponentially small image errors. For $t\ge1$ each fixed derivative grows at most polynomially by Gaussian summation. Rescale $k$ by $\sqrt t$ in \eqref{eq:W} and take the Gaussian Riemann sum. The integral of $u_1^2 e^{-|u|^2}$ over $\R^3$ is $\pi^{3/2}/2$, proving \eqref{eq:Wasym}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:short}]
Smooth approximate point masses show that $K(x+y)$ is a positive kernel on the open half interval. It is smooth away from the cuts by the image formula. Taking a second difference in both slots at $x=y=d/2$ gives $K^{(4)}(d)\ge0$. Symmetry about $T$ gives $K'''(T)=0$. Hence $K'''(d)\le0$ on $(0,T)$ and $K''$ is nonincreasing there.

If $\int_{(0,1]}t^{-3}\,\dd\eta(t)<\infty$, Lemma~\ref{lem:cut} permits three derivatives through the integral at $d=0+$. We get
\begin{equation}\label{eq:contr}
 K'''(0+)=-4\int W(t)\partial_t p_t^T(0)\,\dd\eta(t)>0 ,
\end{equation}
a contradiction. A lower cutoff is already excluded.

To get the sharp power, isolate the only nonuniform image at $d=0$. For $0<d<T/2$ write
\begin{equation}\label{eq:N}
 K''(d)=R(d)+N(d),\qquad
 N(d)=\frac d{\sqrt\pi}\int_{(0,1]} t^{-3/2}W(t)e^{-d^2/t}\,\dd\eta(t).
\end{equation}
By \eqref{eq:Cprime} the remainder $R$ is $C^1$ through zero since all other short-time images stay a positive distance away. The monotonicity of $K''$ implies $N(0+)=\ell$ exists in $[0,\infty]$. If $\ell=0$, then $0\le N(d)\le R(0)-R(d)=O(d)$. Dividing by $d$ and using monotone convergence and \eqref{eq:Wasym} gives the integrability just ruled out. Thus $\ell>0$, possibly infinite.

For $t\ge30d^2$ the integrand of $N(d)-N(4d)/2$ is nonpositive since $2e^{-15d^2/t}\ge1$. For $t<30d^2$ it is bounded above by $C d\,t^{-3}e^{-d^2/t}\le C' d^{-5}$. Also $N(4d)\le N(d)+O(d)$ by monotonicity of $K''$. For small $d$ this proves
\[
 C'd^{-5}\eta((0,30d^2])\ \ge\ N(d)-\tfrac12 N(4d)
 \ \ge\ \tfrac12 N(d)-O(d).
\]
The right side is bounded below by a positive constant. This gives \eqref{eq:liminf}.

For sharpness take $h=0$, $D=(2\pi/L)^2$ and $b>m^2+D$. Use the fixed-geometry law
\begin{equation}\label{eq:tuned}
 \dd\eta(t)=W_{L,0}(t)^{-1}e^{-bt}\,\dd t .
\end{equation}
At infinity $W_{L,0}(t)$ is asymptotic to a positive constant times $t e^{-(m^2+D)t}$, by the first nonzero longitudinal modes. At zero \eqref{eq:Wasym} gives $\eta((0,t])\sim 2t^{5/2}/(5c_L)$. The law is finite, satisfies \eqref{eq:budget} and has $K(d)=G_{\sqrt b}^T(d)^2$. At $d=x+y$ this is a positive combination of the products of $e^{-2\sqrt b x}$, $1$ and $e^{2\sqrt b x}$ with their respective copies in $y$.
\end{proof}

\begin{remark}
The sharpness construction asserts second-order positivity only. Conversely, whenever the second-order test fails there is a smooth $f$ with $\mathcal H(f,f)<0$. The determinant of the two-profile matrix for $0,\epsilon f$ is $\epsilon^2\mathcal H(f,f)+o(\epsilon^2)$. Thus a sign failure at this order already rules out positivity of the exponential kernel on two profiles.
\end{remark}

\section{From small profiles to a duration spectrum}\label{sec:spectrum}

Let
\begin{equation}\label{eq:F}
 F(d)=\int_0^\infty t\,\erfc(d/\sqrt t)\,\dd\gamma(t),\qquad d>0 .
\end{equation}
This function is finite, continuous and tends to zero at infinity by \eqref{eq:budget}. It is the same function in two different experiments.

\begin{proposition}[Two routes to the Laplace class]\label{prop:two}
The second-order test for all $T,L>0$ and $h$ in an open interval about zero is equivalent to \eqref{eq:lap}. Condition 1 of Theorem~\ref{thm:all} also implies \eqref{eq:lap}.
\end{proposition}

\begin{proof}
\emph{Varying the constant connection.}
This is the Hessian argument of \cite[Thm.~1317.1]{RD}. At $h\ne0$ send $T\to\infty$ and $L\to0$ in \eqref{eq:K}, divide by $h^2$ and then let $h\to0$. The surviving terms have $k=0$ in \eqref{eq:W}, with factor $4tq^4 e^{-m^2t-tq^2h^2}/r$ after division. By Lemma~\ref{lem:dom} and \eqref{eq:line} this gives the positive kernel
\[
 \frac{\tr J^4}{r}\,F(x+y).
\]
Positivity on tests gives positivity on points by smooth approximation.

\emph{Zero constant connection.}
For condition 1 we may take $h_j=0$ on every torus by Lemma~\ref{lem:germ}.
In this case the zero spatial mode has no linear insertion at zero. Instead take the coefficient of $s^2v^2$ in $\mathcal W(sf,vg)$. Its matrix on every list is positive by Lemma~\ref{lem:germ}, applying half the second derivative in both slots. Pass along the sequence of condition 1. In the limiting mode the potential is $q^2(s^2f^2+v^2g_\theta^2)$ with $g_\theta(x)=g(-x)$. The exponent vanishes if either variable is zero, and its first possible mixed term has bidegree $(2,2)$. It therefore gives the same coefficient in the exponential. Formula \eqref{eq:duhamel} applied with parameters $s^2,v^2$ yields
\begin{equation}\label{eq:quarticzero}
 \frac{\tr J^4}{4r}\int_0^\infty\!\!\int_0^\infty
 f(x)^2g(y)^2 F(x+y)\,\dd x\,\dd y .
\end{equation}
All smooth compactly supported real tests are in the linear span of squares, since $4f=(f+\chi)^2-(f-\chi)^2$ for a compactly supported smooth $\chi$ equal to one on $\supp f$. Positivity on finite lists of squares gives positivity on this span. Thus $F(x+y)$ is again a positive Hankel kernel. Lemma~\ref{lem:dom} justifies the coefficient limit. No uniform radius of positivity is assumed.

\emph{Recovering the measure.}
The representation theorem for positive Hankel kernels on a real interval \cite[Thms.~3.2 and 3.6]{JNO} gives a positive bilateral Laplace representation. Since $F$ tends to zero at infinity its measure is supported on $(0,\infty)$, so
\[
 F(d)=\int_{(0,\infty)} e^{-\lambda d}\,\dd\omega(\lambda).
\]
Differentiate at $d>0$ and use the Gaussian identity for $e^{-\lambda d}$ to obtain
\begin{align}
 -F'(d)
 &=\frac2{\sqrt\pi}\int_0^\infty \sqrt t\,e^{-d^2/t}\,\dd\gamma(t)
   =\int_{(0,\infty)}\lambda e^{-\lambda d}\,\dd\omega(\lambda)\nonumber\\
 &=\frac1{2\sqrt\pi}\int_0^\infty t^{-1/2} e^{-d^2/t}
       \left(\int \lambda^2 e^{-\lambda^2t/4}\,\dd\omega(\lambda)\right)\dd t .
 \label{eq:invert}
\end{align}
Indeed the integral of $t^{-1/2}\exp(-d^2/t-\lambda^2 t/4)$ in $t$ is $2\sqrt\pi\,e^{-\lambda d}/\lambda$. The differentiated integrals converge locally uniformly for $d>0$. Uniqueness of the Laplace transform in $d^2$, after $t\mapsto 1/t$, gives $t\,\dd\gamma(t)=k(t)\,\dd t$, with $\rho$ the pushforward of $(\lambda^2/4)\dd\omega(\lambda)$ under $\lambda\mapsto\lambda^2/4$. This also excludes a singular part in the duration measure.

By Tonelli's theorem the integral in \eqref{eq:budget} now equals
\[
 \int\left(\int_0^\infty t^2e^{-(b-m^2+u)t}\,\dd t\right)\dd\rho(b).
\]
Finiteness for all $u>0$ forces $b\ge m^2$ almost everywhere. At $u=m^2$ it gives $2\int b^{-3}\,\dd\rho(b)<\infty$. Conversely these conditions imply \eqref{eq:budget}, since $b-m^2+u\ge\min(1,u/m^2)b$. Thus $k$ is finite and completely monotone on $(0,\infty)$.

\emph{Sufficiency for the Hessian.}
Substituting \eqref{eq:lap} into \eqref{eq:K} gives the integral over $\rho$ of
\[
 \frac4r\sum_q\sum_{k\in\Lambda_L^3}
 q^2(k_1+qh)^2\,G_{\sqrt{b+(k_1+qh)^2+|k_\perp|^2}}^T(x+y)^2 .
\]
Each square is a sum of three positive kernels by \eqref{eq:G}. Truncation and passage to the finite pointwise limit prove the assertion.
\end{proof}

\begin{remark}
For exact data, one first recovers $\omega$ from the line kernel and then pushes forward as in \eqref{eq:invert}. The inverse involves Laplace inversion. No stable recovery from noisy measurements is implicit in this uniqueness statement.
\end{remark}

\section{Two boundary values and the reflected determinant}\label{sec:glue}

Assume \eqref{eq:effective} for the fixed-geometry analysis. Changing $q$ to $-q$ can be absorbed by changing $k_1$ to $-k_1$. Remove the neutral modes. Write the remaining labels and measure in the form
\begin{equation}\label{eq:nu}
 \xi=(a,l,B)\in\mathcal A\times\Lambda_L\times[m^2,\infty)=:\Omega,\qquad
 \int U\,\dd\nu=\sum_a\frac{n_a}r\sum_{l\in\Lambda_L}
 \int U(a,l,B)\,\dd\rho_L(B).
\end{equation}
For $R_\xi=\sqrt{B+l^2}$ the mass of $\{R_\xi\le R\}$ is bounded by a polynomial in $1+R$. Indeed $\rho_L([m^2,R^2])\le R^8\int B^{-4}\,\dd\rho_L$, and only $O(1+R)$ longitudinal momenta contribute. The label $B=b+|k_\perp|^2$ is the total transverse and spectral contribution when \eqref{eq:lap} holds. More generally $B$ is the variable in \eqref{eq:effective}.

\subsection{The boundary matrices}

For each $\xi$ consider the half-interval potential and column of solutions
\begin{equation}\label{eq:half}
 V_f=B+(l+a(h+f))^2,\qquad -u_f''+V_fu_f=0,\qquad
 u_f(0)=\binom10,\quad u_f(T)=\binom01 .
\end{equation}
The solution with boundary column $c$ is $u_f^\top c$. Its outward derivatives at $0,T$ are $A_f c$, defining a real symmetric Dirichlet-to-Neumann matrix $A_f=A_f(\xi)$. The subscript distinguishes this matrix from the connection $A$ in \eqref{eq:profile}. With $\phi=u_f^\top c$,
\[
 c^\top A_fc=\int_0^T(|\phi'|^2+V_f|\phi|^2)\,\dd x .
\]
The solution minimizes this energy at fixed endpoints. Comparison with the constant potential $m^2$ gives $A_f\ge m\tanh(mT/2)I$. Integrating by parts with two boundary solutions gives
\begin{align}
 A_f-A_g &=\int_0^T(V_f-V_g)u_fu_g^\top\,\dd x ,\label{eq:aless}\\
 A'_f[v]&=\int_0^T 2a(l+a(h+f))v\,u_fu_f^\top\,\dd x .\label{eq:variation}
\end{align}
These identities hold for real bounded measurable profiles, using the continuously differentiable solutions with absolutely continuous first derivative. Dependence on a finite number of bounded perturbations follows from the Dirichlet resolvent equation.

\begin{lemma}[Interior bounds]\label{lem:interior}
Fix a compact interior interval $I\subset(0,T)$ and a uniform bound on the profiles. There are positive constants $c,C$ independent of $\xi$ such that
\begin{equation}\label{eq:decay}
 \sup_I(|u_f|+|u_f'|)\le Ce^{-cR_\xi},\qquad
 \|A_f-A_g\|\le C(1+R_\xi)e^{-cR_\xi}\|f-g\|_1
\end{equation}
when $f-g$ is supported in $I$. The first and second derivatives of the boundary matrices in fixed bounded directions supported in $I$ also decay exponentially, up to polynomial factors.
\end{lemma}

\begin{proof}
For large $R_\xi$, $V_f\ge R_\xi^2/4$ uniformly. The maximum principle bounds each nonnegative component by the constant-potential solution with that lower potential and the same endpoint values. Its hyperbolic sine formula gives exponential decay on a slightly larger interval. Convexity bounds the derivative on $I$ by secant slopes on the larger interval. The remaining bounded range of $R_\xi$ is uniform by the same reasoning. Formula \eqref{eq:aless} gives the difference bound. For a direction $v$ the differentiated solution is
\[
 \partial_v u_f=-(-\partial_x^2+V_f)_{\rm D}^{-1}
 \big(2a(l+a(h+f))v u_f\big),
\]
where the subscript D means zero Dirichlet boundary data. The inverse has sup norm at most $m^{-2}$ by comparison. Differentiate \eqref{eq:variation} once more and use the interior support of both insertions. This proves the claimed bounds.
\end{proof}

\begin{proposition}[Gluing after mixed subtraction]\label{prop:glue}
On smooth profiles one has
\begin{equation}\label{eq:det}
 \log\mathcal W(f,g)=
 \int_\Omega \log\frac{\det(A_f+A_0)\det(A_0+A_g)}
                        {\det(A_f+A_g)\det(2A_0)}\,\dd\nu .
\end{equation}
The right side extends continuously in $L^1$ to uniformly bounded measurable profiles supported in a common compact interior interval. Positivity on smooth profiles passes to this extension.
\end{proposition}

\begin{proof}
For a fixed label, the Green kernel from the reflected half to the first half is
\begin{equation}\label{eq:glueG}
 G_{f,g}(x,-y)=u_f(x)^\top(A_f+A_g)^{-1}u_g(y).
\end{equation}
Indeed the solution is homogeneous on the first half. Test the weak equation for a point source at $-y$ against a function homogeneous on both halves with a common arbitrary boundary vector. Integration by parts on the test function gives $(A_f+A_g)c=u_g(y)$ for the unknown boundary values $c$. The cuts are identified in the order $0,T$ under reflection.

First sum the transverse factors $e^{-|k_\perp|^2t}$ in \eqref{eq:duhamel}, obtaining $\Theta_L(t)$. Substitute \eqref{eq:effective} for $t\Theta_L(t)\dd\gamma(t)$. Integrating in duration turns the two remaining heat kernels into two resolvents with the shift $B$ included. For variations $v,w$ the result per label is
\begin{align*}
 &\int_0^T\!\!\int_0^T
 V_f'[v](x)V_g'[w](y)G_{f,g}(x,-y)^2\,\dd x\,\dd y\\
 &\hspace{2em}=
 \tr\big[(A_f+A_g)^{-1}A_f'[v](A_f+A_g)^{-1}A_g'[w]\big].
\end{align*}
This is exactly the mixed derivative of $-\log\det(A_f+A_g)$. To justify integration, replace the insertions by absolute values. Positivity of each scalar heat kernel and \eqref{eq:glueG} bound the result on their supports by a polynomial in $R_\xi$ times $e^{-cR_\xi}$ using Lemma~\ref{lem:interior}. This is integrable by \eqref{eq:nu}. Integrating the mixed derivative over the amplitude rectangle proves \eqref{eq:det} without assigning values to any separate infinite-dimensional determinants.

The lower matrix bound and \eqref{eq:decay} give an integrable Lipschitz bound for the log ratios in the $L^1$ metric on the stated sets. Bounded mollification within a slightly larger interior interval approximates any finite family, so the resulting matrices are limits of positive matrices whenever the latter are positive.
\end{proof}

\subsection{Sufficiency of the mass bound}

For $P,Q$ positive definite real symmetric $2\times2$ matrices the kernel $\det(P+Q)^{-\alpha}$ is positive for $\alpha=1/2$ by integrating $e^{-x^\top(P+Q)x}$ over $\R^2$. For $\alpha>1/2$ use
\begin{equation}\label{eq:wishart}
 \int_{Y>0} e^{-\tr((P+Q)Y)}(\det Y)^{\alpha-3/2}\,\dd Y
   =c_\alpha\det(P+Q)^{-\alpha},\qquad 0<c_\alpha<\infty .
\end{equation}
Here $\dd Y$ is Lebesgue measure on the three independent entries. Congruence by $(P+Q)^{-1/2}$ gives the determinant power, with Jacobian $\det(P+Q)^{-3/2}$. At $P+Q=I$ use $Y=UU^\top$ with lower triangular $U$ of positive diagonal $u,v$ and off-diagonal $w$. The Jacobian is $4u^2v$, leaving powers $u^{2\alpha-1}v^{2\alpha-2}$ times a Gaussian. The integral is thus a positive mixture of product kernels. This is the rank-two case of the classical determinant-power results \cite{Sra,SS}.

If the condition on $\rho_L$ in Theorem~\ref{thm:one} holds, each atom $\xi$ of $\nu$ has mass $\alpha=(n_a/r)\rho_L(\{B\})\ge1/2$. Its contribution to the exponential of \eqref{eq:det} differs from $\det(A_f+A_g)^{-\alpha}$ by positive separate factors. The Schur product theorem gives positivity for every finite product. Absolute convergence in Proposition~\ref{prop:glue} gives positivity in the limit. This proves sufficiency.

\section{Separating charges, momenta and a continuum of masses}\label{sec:density}

The reverse implication needs an argument about the profiles. Positivity of a product on a common domain need not imply positivity of each factor. Even at one fixed $B$, the maps $f\mapsto A_f(a,l,B)$ are linked for all $a,l$. We show that first variations at a suitably chosen common background have dense range in two norms at once.

Let $S=\Sym_2(\R)$ with inner product $\tr(XY)$ and put
\[
 \cB=L^2(\nu;S)\cap L^4(\nu;S),\qquad
 \|X\|_{\cB}=\|X\|_2+\|X\|_4.
\]
For a bounded real background $f_*$ of compact interior support define, label by label,
\begin{equation}\label{eq:cayley}
 A_*=A_{f_*},\qquad D_f=A_*^{-1/2}A_f A_*^{-1/2},\qquad
 X_f=(D_f-I)(D_f+I)^{-1}.
\end{equation}
Then $X_{f_*}=0$, $X_f$ is symmetric, $\|X_f(\xi)\|_{\rm op}<1$ and
\begin{equation}\label{eq:tangent}
 \mathcal T v:=\partial_v X_{f_*}
 =\tfrac12 A_*^{-1/2} A'_{f_*}[v] A_*^{-1/2}.
\end{equation}
For variations with common compact interior support Lemma~\ref{lem:interior} gives continuous first and second derivatives in $\cB$ and in the sup norm. In particular $\mathcal T$ maps smooth interior tests into $\cB$.

\begin{lemma}[Simultaneous density]\label{lem:dense}
For any nonempty open interval $I$ with $\overline I\subset(0,T)$ there is a bounded measurable $f_*$ supported in $I$, of arbitrarily small positive sup norm, such that
\[
 \overline{\{\mathcal T v:v\in C_c^\infty(I,\R)\}}^{\,\cB}=\cB .
\]
\end{lemma}

\begin{proof}
\emph{Choice of the background.}
Choose a point $x_0\in I$ and disjoint open intervals with centers $x_j\to x_0$ lying in a compact subinterval of $I$. They may, for example, be the intervals between successive points $x_0+d\,2^{-j}$ for small $d>0$. On interval $j$ set $h+f_*=H_j$ where every tail of $(H_j)$ is dense in a fixed nondegenerate closed interval about $h$. Take $f_*=0$ off the intervals. The interval of heights can be arbitrarily short. The use of this measurable background is justified by Proposition~\ref{prop:glue}. It will only be used as a common point at which to differentiate.

\emph{An annihilating functional.}
By embedding $\cB$ diagonally in $L^2\oplus L^4$ and using Hahn--Banach, any continuous functional is represented under the trace integral by some $F\in L^2(\nu;S)+L^{4/3}(\nu;S)$. Suppose it annihilates all $\mathcal T v$. Write
\[
 u=u_{f_*},\qquad C=\tfrac12 A_*^{-1/2}F A_*^{-1/2},\qquad
 M(x)=[u(x),u'(x)]^\top C [u(x),u'(x)] .
\]
These matrices depend on $\xi$. By Lemma~\ref{lem:interior}, on a common interior neighborhood of the intervals
\begin{equation}\label{eq:annbound}
 |M(x,\xi)|\le C_0 e^{-cR_\xi}|F(\xi)|.
\end{equation}
This bound is integrable even after multiplication by any polynomial in $R_\xi$, by H\"older's inequality and polynomial volume growth. In each interval, with its constant height $H$, equations \eqref{eq:variation} and \eqref{eq:tangent} imply
\begin{equation}\label{eq:ann}
 \int s_H\, u(x)^\top C u(x)\,\dd\nu=0,\qquad
 s_H=2a(l+aH),\qquad \mu_H^2=B+(l+aH)^2 .
\end{equation}
Testing first gives the identity almost everywhere there. Continuity gives it at every interior point.

\emph{Separation at one height.}
Write $\mu=\mu_H$ and evaluate $M$ at the center $x_j$ of this interval. For a displacement $z$ within the interval,
\[
 u(x_j+z)=u(x_j)\cosh(\mu z)+u'(x_j)\frac{\sinh(\mu z)}{\mu}.
\]
In $u(x_j+z)^\top C u(x_j+z)$ the coefficients of $e^{\pm2\mu z}$ are
\[
 E_\pm=\tfrac14(M_{11}+M_{22}/\mu^2)\ \pm\ M_{12}/(2\mu).
\]
The remaining coefficient is independent of $z$. Thus \eqref{eq:ann} is the vanishing of a bilateral Laplace transform on an interval about zero. The measure is the sum of the pushforwards of $s_H E_\pm\dd\nu$ by $\pm2\mu$, together with an atom at zero from the constant term. Bound \eqref{eq:annbound} gives an exponential moment since $\mu\le R_\xi+C_1$. Analytic continuation to a strip and Fourier uniqueness give the zero measure. The two open half-lines and zero are disjoint since $\mu\ge m>0$. Reflecting the negative half-line, adding and subtracting the two identities, and testing with $\mu^2e^{-t\mu^2}$ or $\mu e^{-t\mu^2}$ gives, for every $t>0$,
\begin{align}
 \int s_H e^{-t\mu_H^2}
       (\mu_H^2 M_{11}(x_j)+M_{22}(x_j))\,\dd\nu&=0,\label{eq:height1}\\
 \int s_H e^{-t\mu_H^2} M_{12}(x_j)\,\dd\nu&=0 .\label{eq:height2}
\end{align}
No separation of coincident frequencies has been used.

\emph{Varying the height at a common point.}
For each real $H$ in the interval of heights choose a subsequence $H_j\to H$. The functions $u,u'$ are continuous through $x_0$ even with this measurable potential. Dominated convergence using \eqref{eq:annbound} gives \eqref{eq:height1}--\eqref{eq:height2} with $M=M(x_0)$ for every such $H$. This matrix is now independent of the variable $H$. For each $t>0$ both identities extend to all complex $H$. Indeed the exponential in the integrands has modulus
\[
 e^{-tB-t(l+a\Re H)^2+ta^2(\Im H)^2},
\]
and the remaining factors have polynomial bounds on compact sets of heights.

\emph{Separating the charges and longitudinal modes.}
For either of the two identities put $H=\ii y$, $y\in\R$. It takes the form
\begin{equation}\label{eq:periodic}
 \sum_{a\in\mathcal A} e^{ta^2y^2}
 \sum_{j=0}^3 y^j P_{a,j}(y)=0,\qquad
 P_{a,j}(y)=\sum_{l\in\Lambda_L} c_{a,l,j}(t)e^{-2\ii taly}.
\end{equation}
The coefficients result from integrating over $B$ and include the factor $e^{-tl^2}n_a/r$. The series are absolutely convergent by \eqref{eq:annbound}. Each $P_{a,j}$ is continuous and periodic of period $L/(2ta)$. Divide by the Gaussian with the largest $a$. The corresponding polynomial with periodic coefficients tends to zero as $y\to+\infty$, since every remaining summand decays exponentially times a polynomial. Along $y=y_0+nL/(2ta)$ this is an ordinary polynomial tending to zero. Each coefficient therefore vanishes at every $y_0$. Remove that charge and repeat. Fourier uniqueness now gives every $c_{a,l,j}(t)=0$.

\emph{Separating the masses.}
Fix $a,l$ and let $\widehat M_{ij}(t)=\int e^{-tB}M_{ij}(x_0,a,l,B)\,\dd\rho_L(B)$. After removing the nonzero common factors, the two polynomial identities just obtained are, for $z=l+aH$,
\[
 z\big[z^2\widehat M_{11}(t)-\partial_t\widehat M_{11}(t)
          +\widehat M_{22}(t)\big]=0,\qquad
 z\widehat M_{12}(t)=0 .
\]
They hold identically in $z$. The cubic and the second identity give $\widehat M_{11}=\widehat M_{12}=0$ for all $t>0$, whence also $\widehat M_{22}=0$. Uniqueness of the Laplace transform gives $M(x_0)=0$ almost everywhere for each $a,l$. The countably many exceptional sets are harmless. The columns $u(x_0),u'(x_0)$ form an invertible matrix since the two endpoint solutions have nonzero constant Wronskian. Thus $C=0$ and $F=0$ almost everywhere. This proves density.
\end{proof}

The argument only uses bounded measurable profiles inside a continuity extension of the original smooth test. In particular it imposes no experimental requirement to generate discontinuous connections. It supplies density with no bound on the size of a test needed to approximate a prescribed spectral direction.

\section{The atom test and proof of the classification}\label{sec:proof}

\subsection{Removing the second variation}

Suppose positivity holds near zero in Theorem~\ref{thm:one}. Lemma~\ref{lem:germ} and Proposition~\ref{prop:glue} give positivity at and around the background $f_*$ of Lemma~\ref{lem:dense}. Normalize once more by setting
\[
 \mathcal W_*(f,g)=
 \frac{\mathcal W(f,g)\mathcal W(f_*,f_*)}{\mathcal W(f,f_*)\mathcal W(f_*,g)} .
\]
This is a positive diagonal congruence. It replaces $A_0$ in \eqref{eq:det} by $A_*$. The identity
\[
 (D_f+I)(I-X_f X_g)(D_g+I)=2(D_f+D_g)
\]
does not require commutation of $D_f$ and $D_g$. Taking determinants in \eqref{eq:det} gives
\begin{equation}\label{eq:logX}
 \mathcal W_*(f,g)=\exp\left[-\int\log\det(I-X_fX_g)\,\dd\nu\right].
\end{equation}
Near $f_*$, with $X=X_f$, $Y=X_g$, the terms through bidegree $(2,2)$ in the matrix arguments are
\begin{align}
 1+\langle X,Y\rangle_2+Q(X,Y),\qquad
 Q(X,Y)=\tfrac12\left[\langle X,Y\rangle_2^2+
       \int\tr(XYXY)\,\dd\nu\right],\label{eq:Q}
\end{align}
where $\langle X,Y\rangle_2=\int\tr(XY)\,\dd\nu$. Indeed the logarithmic series has terms $\int\tr((XY)^j)\,\dd\nu/j$. For small amplitudes $\|X\|_\infty,\|Y\|_\infty$ are small by \eqref{eq:decay}. Terms $j\ge3$ are controlled by the integral of $|X|^2|Y|^2$ times a convergent geometric tail in the sup norms. They start at order three in each amplitude. The expansion holds for each fixed finite collection of directions.

\begin{lemma}[Transfer of the quadratic term]\label{lem:jets}
Positivity of $\mathcal W_*$ implies that $Q$ is a positive kernel on $\cB$.
\end{lemma}

\begin{proof}
For a smooth direction $v$ write
\[
 X_{f_*+sv}=s\mathcal T v+s^2 U_v+o(s^2),\qquad
 U_v=\tfrac12\partial_v^2 X_{f_*}\in\cB .
\]
Given $v_1,\ldots,v_N$, use Lemma~\ref{lem:dense} to choose smooth $w_{i,n}$ with $\mathcal T w_{i,n}\to U_{v_i}$ in $L^2$. Apply the operators
\[
 \tfrac12\partial_{v_i}^2-\partial_{w_{i,n}}
\]
at $f_*$ in both slots, with indices $i,j$. By finite differences the resulting matrix is positive. Equation \eqref{eq:Q} identifies its entries as
\[
 \langle U_{v_i}-\mathcal T w_{i,n},U_{v_j}-\mathcal T w_{j,n}\rangle_2
       +Q(\mathcal T v_i,\mathcal T v_j).
\]
The first part tends to zero. This removes the second variation of the boundary map, which could otherwise mask a negative direction. Finally $Q$ is continuous on $\cB\times\cB$ by H\"older's inequality with four $L^4$ factors for the integral. Another application of Lemma~\ref{lem:dense} gives the assertion.
\end{proof}

\subsection{Localization and the determinant threshold}

For any measurable $E\subset\Omega$ with $0<w=\nu(E)<\infty$, restrict $Q$ to $X=M\one_E$, $Y=N\one_E$, $M,N\in S$. Since $\tr((MN)^2)=(\tr MN)^2-2\det M\det N$, the resulting polynomial kernel is
\begin{equation}\label{eq:localized}
 Q_E(M,N)=\tfrac12\big[w(w+1)(\tr MN)^2-2w\det M\det N\big].
\end{equation}
In coordinates $M=\left(\begin{smallmatrix}x&z\\z&y\end{smallmatrix}\right)$ let $\mathfrak D_M=\partial_x\partial_y-\tfrac14\partial_z^2$. One has $\mathfrak D_M\det M=3/2$ and $\mathfrak D_M(\tr MN)^2=2\det N$. Derivative positivity now implies
\begin{equation}\label{eq:threshold}
 0\le \mathfrak D_M\mathfrak D_N Q_E(0,0)=\tfrac34w(2w-1).
\end{equation}
This is the familiar local rank-two determinant obstruction \cite{Sra,LJ}. Here its argument $w$ is the measure of an arbitrary set of labels.

\begin{proof}[Proof of Theorem~\ref{thm:one}]
Every measurable set of finite positive $\nu$-measure has mass at least $1/2$. A locally finite Borel measure on the label space with this property is purely atomic. Indeed on each compact set of a countable exhaustion there are only finitely many point masses, each of size at least $1/2$. If the remaining restriction were nonzero, shrinking balls about a point of its support would have positive masses tending to zero. Applying this observation to \eqref{eq:nu} for each $a$ and any fixed $l$ gives pure atomicity of $\rho_L$ and
\[
 (n_a/r)\rho_L(\{B\})\ge1/2
\]
at every atom for every $a$. This is the claimed bound. Sufficiency was proved following \eqref{eq:wishart}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Condition 1 gives \eqref{eq:lap} by Proposition~\ref{prop:two}. Apply Theorem~\ref{thm:one} on the same sequence. On each bounded interval $[m^2,M]$, $\rho_{L_j}$ agrees exactly with $\rho$ once $m^2+(2\pi/L_j)^2>M$. Hence $\rho$ has the asserted atomic form and the same mass bound on every such interval. This is condition 3. Conversely \eqref{eq:atoms} implies that every atom of $\rho_L$ has at least the required weight for any $L$. Theorem~\ref{thm:one} gives condition 2, which implies condition 1.
\end{proof}

\subsection{Examples and a stability limitation}

\begin{example}[Positive Hessians with a negative full test]\label{ex:cont}
Take $\rho$ to be Lebesgue measure on $[m^2,m^2+1]$. Then $\dd\eta=(1-e^{-t})\dd t/t^2$. Every second-order test in Proposition~\ref{prop:two} passes. Since $\rho_L$ has a continuous part for every $L$, the full kernel fails near zero on each torus. A single atom of mass $0<w<w_*$ also passes all these Hessian tests and fails the full test at every geometry, since its lowest shifted mass receives only the zero transverse momentum.
\end{example}

\begin{example}[A fixed period hides a small mass]\label{ex:collision}
Let $r=1$, $J=1$, $b\ge m^2$, $D=(2\pi/L)^2$, and put
\[
 \rho=\sum_{n\ge0} w_n\delta_{b+nD},\qquad
 w_1=\epsilon\in(0,1/2),\quad w_n=1/2\quad(n\ne1).
\]
The moment condition holds. All shifted points at period $L$ lie on the same progression. The mass at $b+D$ is $\epsilon+4(1/2)$ because of the four unit transverse momenta. All other masses receive at least $1/2$ from zero transverse momentum. The full test therefore passes. Keep $\eta$ fixed and replace $L$ by $L/2$. The first nonzero transverse shift is now $4D$, so the mass at $b+D$ is $\epsilon$ and positivity fails.
\end{example}

\begin{example}[Normalization and charge degeneracy]
For $J=\diag(1,-1)$ the threshold is $1/2$. For $J=\diag(1,2)$ it is $1$, since the two absolute charges can be distinguished. Adding a neutral line to a single charged line also raises the threshold from $1/2$ to $1$ when the trace is normalized by the full rank. These changes follow directly from \eqref{eq:w}.
\end{example}

\begin{proposition}[Arbitrarily close finite data with opposite classifications]\label{prop:stability}
Fix $b\ge m^2$ and $w\ge w_*$. Replace $w\delta_b$ by the uniform measure of mass $w$ on $[b,b+\epsilon]$, $\epsilon>0$. On any fixed finite set of geometries and finite profile lists, the entrywise error in $\log\mathcal W$ is $O(\epsilon)$, although full positivity changes from true to false on every torus. The same estimate holds for any fixed finite list of amplitude derivatives of $\log\mathcal W$.
\end{proposition}
\begin{proof}
The absolute difference of the densities $k$ is at most $w e^{-bt}\epsilon t/2$ by $1-e^{-v}\le v$. For each entry the error is at most
\[
 \tfrac12 w\epsilon\int_0^\infty e^{-bt}|\delta Z(f,g;t)|\,\dd t .
\]
This is finite by the bounds of Lemma~\ref{lem:dom}, which apply also to any fixed amplitude derivatives. Theorem~\ref{thm:one} gives the change of classification. In particular, a finite collection of strictly positive definite Gram matrices can remain strictly positive definite under this change.
\end{proof}

\section{Recovering the transverse spectrum at fixed spatial period}\label{sec:period}

We prove Theorem~\ref{thm:period}. The main obstacle is the sum over longitudinal momenta. An oscillatory test measures a positive spectrum with \emph{all} spatial momenta included. Removing the longitudinal sum first gives a signed measure. Positivity of the original kernel will force its sign.

\subsection{Averaging the linear insertion}

Write $D=(2\pi/L)^2$ and
\[
 \vartheta(t)=\sum_{n\in\bZ} e^{-Dn^2t},\qquad
 \Theta_L(t)=\vartheta(t)^2 .
\]
By Lemma~\ref{lem:germ} we may use $h=0$ on each torus. Take a finite list of half profiles. Replace every $f$ by $f_N(x)=\sqrt2\,f(x)\cos(Nx)$, and similarly for $g$. Take the coefficient of $s^2v^2$ in $\mathcal W(sf_N,vg_N)$ as in Proposition~\ref{prop:two}. Its matrix is positive for each $N$ at every geometry in condition 1 of Theorem~\ref{thm:period}. At fixed $T$ its limit as $N\to\infty$ is
\begin{equation}\label{eq:osc}
 \frac{\tr J^4}{r}\int_0^T\!\!\int_0^T f(x)^2g(y)^2
 \left(\int_0^\infty t\,\vartheta(t)^3 C_t^T(x+y)\,\dd\gamma(t)\right)\dd x\,\dd y.
\end{equation}

To verify the limit, first fix the duration and the mode. Expand about the constant potential $|k|^2$ by the time-ordered semigroup formula. In the positive half the perturbation has the two terms
\[
 2q k_1s f_N,\qquad q^2s^2 f_N^2
\]
and the reflected half has their counterparts. Each coefficient of interest is a finite sum of integrals with a separate spatial variable for each insertion. The kernel products are integrable over the variables and ordered time simplex. Indeed after bounding the inserted profiles by constants, convolution leaves a free heat trace times the simplex volume. The diagonals of coincident insertion times have zero measure. Any term with a linear insertion tends to zero by the Riemann--Lebesgue lemma in its own spatial variable, expanding all other oscillatory factors into exponentials as well. A squared profile contributes its mean factor since $2\cos^2(Nx)=1+\cos(2Nx)$. Thus the mixed coefficient of order $(1,1)$ in the exponent tends to zero, and at order $(2,2)$ exactly one quadratic insertion in each half survives. Formula \eqref{eq:duhamel} then gives \eqref{eq:osc}, since $\sum_k e^{-t|k|^2}=\vartheta(t)^3$. The additional term from exponentiation is half the square of the vanishing mixed coefficient. All passages through the mode sum and duration integral follow by Cauchy bounds on the mixed difference in Lemma~\ref{lem:dom}, uniform in $N$ because only sup norms and supports enter.

Let $T_j\to\infty$ on fixed compact supports. The same domination and the span of squares give a positive line Hankel kernel with \eqref{eq:F} modified by replacing $\dd\gamma$ by $\vartheta^3\dd\gamma$. The latter measure need not satisfy the original third-moment condition. For \eqref{eq:F} and \eqref{eq:invert} only separated-point integrability and differentiation are used, which still hold because $\vartheta^3=O(1+t^{-3/2})$. We obtain
\begin{equation}\label{eq:fulltheta}
 t\vartheta(t)^3\dd\gamma(t)
 =\left(\int e^{-bt}\,\dd\widetilde\rho(b)\right)\dd t,\qquad
 \widetilde\rho\ge0 .
\end{equation}
For every $u>0$, integrating the left side against $t^4 e^{(m^2-u)t}$ gives a finite integral by \eqref{eq:budget}. As in Proposition~\ref{prop:two}, this implies support in $[m^2,\infty)$ and $\int b^{-5}\,\dd\widetilde\rho<\infty$.

\subsection{Removing one theta factor}

The Jacobi product \cite[Eq.~20.5.3]{DLMF} gives, for $|z|<1$,
\begin{equation}\label{eq:jacobi}
 \left(\sum_{n\in\bZ}z^{n^2}\right)^{-1}
 =\prod_{j\ge1}(1-z^{2j})^{-1}(1+z^{2j-1})^{-2}
 =\sum_{n\ge0}c_n z^n .
\end{equation}
There is a constant $C$ with $|c_n|\le e^{C\sqrt n}$ for $n\ge1$. In fact the absolute coefficients are majorized by those of $\prod_{j\ge1}(1-z^j)^{-2}$. At $z=e^{-v}$ the logarithm of the latter product is
\[
 2\sum_{k\ge1}\frac1{k(e^{vk}-1)}
 \le\frac2v\sum_{k\ge1}k^{-2}.
\]
Taking $v=n^{-1/2}$ proves the bound. Define the locally finite signed measure
\begin{equation}\label{eq:signed}
 \sigma=\sum_{n\ge0}c_n(\tau_{nD})_\#\widetilde\rho .
\end{equation}
Its Laplace transform converges absolutely at every $t>0$ and represents $t\Theta_L(t)\dd\gamma(t)$ as in \eqref{eq:effective}, with $\sigma$ in place of $\rho_L$. Moreover for some $\kappa>0$,
\begin{equation}\label{eq:expmoment}
 \int e^{-\kappa\sqrt B}\,\dd|\sigma|(B)<\infty .
\end{equation}
Indeed $\sqrt{b+nD}\ge(\sqrt b+\sqrt{nD})/\sqrt2$, so the coefficient estimate and the polynomial growth of $\widetilde\rho$ suffice.

\subsection{The sign of the recovered measure}

Define $\nu_s$ by \eqref{eq:nu} with $\sigma$ in place of $\rho_L$. By \eqref{eq:expmoment} and $R_\xi\ge(\sqrt B+|l|)/\sqrt2$, there exists $\kappa_1>0$ with $\int e^{-\kappa_1R_\xi}\dd|\nu_s|<\infty$. We only need one sufficiently long time circle from the sequence. Restrict profiles to the middle interval $I=(T/3,2T/3)$.

We detail the estimates for this signed step. Work with profiles of sup norm at most two, $h=0$, and $T\ge1$. For large $R_\xi$, comparison with $R_\xi^2/4$ gives
\[
 |u_f(x)|\le C e^{-R_\xi T/8}\quad(T/4\le x\le3T/4).
\]
The secant-slope argument on this interval gives the same exponential bound for $|u_f'|$ on $\overline I$, with a constant independent of large $R_\xi$. The threshold for large $R_\xi$ can be fixed independently of $T$. Choose $T=T_j$ so large that $T/8>4(\kappa_1+1)$. All polynomial factors in the estimates of Lemma~\ref{lem:interior} are then absorbed by the exponential decay. We use this margin twice.
\begin{enumerate}
\item The absolute-insertion bound in Proposition~\ref{prop:glue} holds with $|\nu_s|$. Thus \eqref{eq:det} holds on these central profiles with the signed measure $\nu_s$, by Fubini applied to the absolutely integrated Green products. The same bound gives the $L^1$ extension for profiles compactly supported in $I$.
\item Lemma~\ref{lem:dense} applies with $|\nu_s|$ in place of $\nu$. Indeed the only growth requirement in that proof is integrability of \eqref{eq:annbound} with polynomial factors and with some positive exponential moment. The displayed interior bound gives this by H\"older's inequality and the choice of $T$. The Fourier and Laplace uniqueness arguments use the positive measure $|\sigma|$ in each label.
\end{enumerate}
By Lemma~\ref{lem:germ} and the extension above we can recenter at the measurable background of Lemma~\ref{lem:dense} with sup norm less than one. The mixed first derivatives in \eqref{eq:logX} now give
\[
 0\le\int \tr((\mathcal T v)^2)\,\dd\nu_s
\]
for all smooth $v$ supported in $I$. This form is continuous in $L^2(|\nu_s|)$ and the dense range in the intersection suffices to test $M\one_E$ on every set of finite $|\nu_s|$-measure. A negative set would contradict the inequality for any nonzero $M\in S$. Hence $\nu_s\ge0$, and therefore $\sigma\ge0$. Integrating its Laplace density against $t^3$ as after \eqref{eq:transverse} now gives the moment in \eqref{eq:effective}.

We have proved \eqref{eq:effective} from condition 1. Theorem~\ref{thm:one} then gives condition 3 and its sufficiency for condition 2. The converse from 2 to 1 is immediate. This completes the proof of Theorem~\ref{thm:period}.

\begin{corollary}[A finite measure with full positivity at fixed spatial period]\label{cor:finite}
Fix $L$ and take $b>m^2$. The finite, nonzero law
\begin{equation}\label{eq:finite}
 \dd\eta(t)=\frac{w_*e^{-(b-m^2)t}}{t\Theta_L(t)}\,\dd t
\end{equation}
gives reflection positivity for every $T,h$ and all profiles at this $L$. More generally, for any nonzero law in Theorem~\ref{thm:period} satisfying condition 2,
\[
 \lim_{t\downarrow0}\frac{\eta((0,t])}{t}
     =\frac{4\pi}{L^2}\rho_L([m^2,\infty))\ \ge\ \frac{4\pi w_*}{L^2},
\]
allowing infinity. The coefficient is sharp.
\end{corollary}
\begin{proof}
In \eqref{eq:finite}, $\rho_L=w_*\delta_b$. The density tends to $4\pi w_*/L^2$ at zero and decays exponentially at infinity. In the general case solve \eqref{eq:effective} for the density of $\eta$ and use $t\Theta_L(t)\to L^2/(4\pi)$ and monotone convergence in the spectral integral. Its average over $(0,t]$ has the same limit.
\end{proof}

This corollary explains the role of varying the spatial period in Theorem~\ref{thm:all}. The fixed-$L$ experiment includes an entire tower of transverse momenta at each duration. The factor in \eqref{eq:finite} compensates for that tower at the chosen period. The resulting finite measure cannot work simultaneously at all periods.

\section{What the return law fixes about gauge and curvature response}\label{sec:response}

We now give a consequence for the return experiments of \cite{survey,supp,RD}. To discuss curvature, we specify separately how the experiment is extended to smooth closed Riemannian four-manifolds. No variation of the metric was used to prove positivity.

\subsection{Calibrating the survival rate}

A short derivation identifies the parameter $m^2$ independently of the closed-path statistic. On a finite graph let $\mu_i>0$ be vertex masses, $c_{ij}=c_{ji}\ge0$ conductances and $U_{ij}=U_{ji}^{-1}$ unitary transport from $j$ to $i$. Write
\[
 (L_U f)_i=\mu_i^{-1}\sum_j c_{ij}(f_i-U_{ij}f_j),\qquad
 Q=L_U+uI,\qquad u=m^2.
\]
Use the real part of the $\mu$-weighted Hermitian inner product. Pairing edge orientations gives $(f,L_Uf)_\mu=\sum_{\{i,j\}}c_{ij}|f_i-U_{ij}f_j|^2$. Let $X$ be the stationary walk with jump rates $c_{ij}/\mu_i$, let $P_{0s}$ transport back to the initial point along the walk, and let $\tau$ be an independent exponential time of rate $u$. At the starting point choose a centered independent tag $e$ of identity covariance in real coordinates. With $M_0=\sum_i\mu_i$,
\begin{equation}\label{eq:open}
 Y(f)=\sqrt{M_0u/2}\int_0^\tau (e,P_{0s}f(X_s))_{\R}\,\dd s,\qquad
 \mathbb E[Y(f)Y(g)]=(f,Q^{-1}g)_\mu .
\end{equation}
Indeed for times $s,s+w$, $w>0$, averaging the tag cancels the common transport. Conditioning on the first jump gives the semigroup $e^{-wL_U}$ for the remaining transported segment. Stationarity and survival give the ordered contribution
\[
 \frac u2\int_0^\infty e^{-us}\,\dd s
       \int_0^\infty(f,e^{-wQ}g)_\mu\,\dd w=\tfrac12(f,Q^{-1}g)_\mu .
\]
Self-adjointness gives the other half. Integrability follows from finite dimension and $\mathbb E\tau^2<\infty$. With trivial transport and a normalized constant test the variance is $1/u$. The normalization in \eqref{eq:open} itself uses $u$, so a raw lifetime measurement or equivalent calibration is required. This concerns diffusion time.

\subsection{The scalar reference}

On a closed path use $H=r^{-1}\Re\tr P_{0t}$. Take survival indicators $M_1,M_2$ independent of the path, with marginal probability $s=e^{-m^2t}$ and pair probability $s_2$. Compare the scores $M_1(1-H)-(1-M_1)$ and $M_1M_2-M_1H$ on returns, assigning zero otherwise. The sums of expectations over starting points have the form
\begin{equation}\label{eq:B}
 B_\delta(t)=s(t)(Z_0(t)-Z_A(t))-\delta(t) Z_0(t),\qquad
 \delta_1=1-s,\quad\delta_2=s-s_2.
\end{equation}
This follows from the diagonal scalar and transported semigroups on the graph. Here $Z_0$ is the scalar trace and $Z_A$ the complex connection trace divided by $r$. We take their smooth counterparts as input on a manifold. A derivation by graph refinement requires trace convergence at each fixed positive duration before the short-time limit.

The negative of the score in \eqref{eq:B} contributes $+sZ_A$ to the log weight. Mixed subtraction on the torus gives precisely \eqref{eq:kernel} for either score. This holds at all durations, for any choice of $\delta$ independent of the profiles. The reflection test cannot distinguish the two rules by increasing the number or amplitude of the profiles.

For the minimal scalar and connection Laplacians put
\[
 \cY=-\int_M\tr(F_A^{ij}F_{A,ij})\,\dd V_g,\qquad
 \cR=\int_M R_g\,\dd V_g .
\]
We use anti-Hermitian curvature and the full matrix trace in $\cY$. Write $\Delta$ for a difference between two backgrounds of equal volume $V$ and the same rank. With the scalar curvature convention of \cite[Eqs.~(4.27)--(4.28)]{Vas}, the classical coefficients are
\[
 (4\pi t)^2Z_0=V+t\cR/6+O(t^2),\qquad
 (4\pi t)^2(Z_0-Z_A)=t^2\cY/(12r)+O(t^3).
\]
Purely metric terms in the second difference cancel by rank normalization. If $\delta(t)=d\,t+o(t)$ then
\begin{equation}\label{eq:response}
 \Delta B_\delta(t)\ \longrightarrow\
 C_\delta=\frac1{(4\pi)^2}
 \left(\frac{\Delta\cY}{12r}-\frac{d\,\Delta\cR}{6}\right).
\end{equation}
The common volume term cancels exactly before expanding $\delta$. These coefficients and the dependence on the reference were derived in \cite{survey,supp,RD}. The relative sign in \eqref{eq:response} uses the subtraction in \eqref{eq:B}. For comparison the ordinary full trace of $D_A^*D_A+m^2 I$ has contributions $(-\cY/12-rm^2\cR/6)/(4\pi)^2$ at order $t^0$ from these two invariants. The factor two already comes from the standard heat coefficients.

\subsection{A sharp minimum for the divergent response}

\begin{theorem}[Minimum logarithmic coefficient]\label{thm:log}
Suppose the equivalent conditions of Theorem~\ref{thm:all} hold with $\eta\ne0$. Fix $t_0>0$ and let $\delta$ be Borel and locally bounded on $(0,t_0]$ with the expansion above. Put
\[
 A_{\rm tot}=\sum_j w_j,\quad
 M_\epsilon=\eta([\epsilon,t_0]),\quad
 S_\epsilon=\int_{[\epsilon,t_0]}\Delta B_\delta(t)\,\dd\eta(t).
\]
Then
\begin{equation}\label{eq:div}
 \frac{M_\epsilon}{\log(t_0/\epsilon)}\longrightarrow A_{\rm tot}\ge w_*,
 \qquad
 \frac{S_\epsilon}{M_\epsilon}\longrightarrow C_\delta .
\end{equation}
The first limit may be infinite. The minimum $w_*$ is attained precisely by a single spectral atom of mass $w_*$ at any $b\ge m^2$. At a fixed metric with $\Delta\cY>0$, the least possible coefficient of $\log(t_0/\epsilon)$ in the sense of the limit of the quotient is
\[
 \frac{w_*\,\Delta\cY}{12r(4\pi)^2}.
\]
\end{theorem}

\begin{proof}
Equation \eqref{eq:atoms} gives
\[
 \dd\eta(t)=\frac{\dd t}{t}\sum_j w_j e^{-(b_j-m^2)t}.
\]
The numerator increases to $A_{\rm tot}$ as $t\downarrow0$. An average against $\dd t/t$ has the same limit, also for an infinite sum by truncation from below. The atomic bound gives the minimum and the equality statement. In particular $M_\epsilon\to\infty$. Any fixed interval $[\sigma,t_0]$, $\sigma>0$, contributes a bounded amount to $S_\epsilon$. Below $\sigma$ the difference from the constant $C_\delta$ can be made uniformly small by \eqref{eq:response}. This proves the second limit and the fixed-metric assertion.
\end{proof}

If $A_{\rm tot}=\infty$ and $C_\delta\ne0$, the magnitude grows faster than the logarithm. When $C_\delta=0$ the result only gives $o(M_\epsilon)$. Dividing the cost by $M_\epsilon$ reads off the leading coefficient. Rescaling the exponent by a small number can violate the atom bound, and imposing any positive lower cutoff violates Theorem~\ref{thm:short}. Positivity of the limiting mixed kernel and positivity at a finite cutoff must be tested separately.

\begin{corollary}[A range left invisible by the full test]\label{cor:range}
Write the limiting cost per unit $M_\epsilon$ as $c_F\Delta\cY-c_R\Delta\cR$. For every nonzero admissible law of Theorem~\ref{thm:all}, the first rule in \eqref{eq:B} gives $c_R/c_F=2rm^2$. For the second rule, if $s_2=1-vt+o(t)$, the sharp range at the same law is
\[
 \frac{c_R}{c_F}=2r(v-m^2)\in[0,2rm^2].
\]
The range requires only a pair of indicators with the specified marginals. Every value is also attained by a consistent family of arbitrarily many labels.
\end{corollary}
\begin{proof}
Equation \eqref{eq:response} gives $c_R/c_F=2rd$. The elementary event bounds $2s-1\le s_2\le s$ suffice to give $m^2\le v\le2m^2$. For $p\in[0,1]$, use one common loss clock of rate $(1-p)m^2$ and an independent clock of rate $pm^2$ per label, all independent of the walk. A label survives if neither relevant clock has rung. Joint survival for $n$ labels is $\exp(-[1-p+np]m^2t)$. Thus $v=(1+p)m^2$, as in the construction of \cite{supp}. All these choices give exactly the same mixed kernel.
\end{proof}

Only the initial pair rate is identified by this ratio. If the first rule assigns a penalty $\lambda$ to a lost label, replacing $\delta_1$ by $\lambda(1-s)$, the ratio becomes $2r\lambda m^2$ without changing the profile kernel. A common nonminimal potential $\xi R_g$ in both heat operators changes the scalar coefficient $1/6$ to $1/6-\xi$ and multiplies the ratio by $1-6\xi$. These are further inputs. None of the ratios identifies a measured Newton constant.

\section{Numerical witnesses and scope}

For a short-time obstruction with smooth tests take $T=1$, $L=2\pi$, $J=1$, $r=1$, $h=0$, $m=1/2$ and
\[
 \eta=\tfrac14\delta_{0.16}+\tfrac12\delta_{0.60}+\tfrac14\delta_{1.30}.
\]
With $K$ as in \eqref{eq:K}, the image sum gives $K'''(0+)\simeq353.190$ and $K^{(4)}(0.4)\simeq-686.618$. Use translates of a unit-integral bump proportional to $\exp[-1/(1-u^2)]$ on $|u|<1$ and zero otherwise, with $u=(x-x_c)/0.025$. The following are values of the Hessian on these tests.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Centers $x_c$ & Quantity & Numerical value\\
\midrule
$0.05,0.15$ & Gram determinant & $-2.54394108$\\
$0.05,0.15$ & Least eigenvalue & $-0.15333659$\\
$0.1,0.2,0.3$ & Form at $(1,-2,1)$ & $-0.06963514$\\
\bottomrule
\end{tabular}
\end{center}
The signs agree with Theorem~\ref{thm:short}. The example \eqref{eq:tuned} at $b=3.25$ instead gives a finite measure of total mass approximately $0.00777439$ and a positive kernel of rank three. For comparison, the full positive example \eqref{eq:finite} with $b=1.25$ and $w_*=1/2$ has total mass approximately $0.15595321$. The corresponding universal single-atom law omits the denominator $\Theta_L$ and has infinite total mass.

There is also a simple numerical illustration of the need to vary the background. Use \eqref{eq:half} with $l=a=1$, $h=0$ and $B=0.3,16$. For each mass sample the three independent entries of the matrix integrand in \eqref{eq:variation} with the factor $v$ omitted. At $x=0.05,0.25,0.45,0.55,0.75,0.95$ this gives a $6\times6$ matrix. For a constant zero profile the two masses share a constant solution product and the smallest singular value is numerically zero. For the two half-interval heights $0.2$ and $1.3$ it is about $2.64\cdot10^{-4}$. This is an interval calculation with prescribed endpoint values. Interior collars can be restored by approximation. The finite matrix illustrates the mechanism only. The density proof handles the unbounded set of labels.

\paragraph{Scope and open questions.}
The tests classify one tangential generator on flat product tori with cubic spatial periods. Allowing general spatial dependence or noncommuting components changes the boundary data. One further question is whether positivity on a single torus forces \eqref{eq:effective} without assuming a sequence of time lengths. The short-time obstruction alone does not answer this. Even the complete classification over the present family supplies no measure on metrics and no nonlinear gravitational evolution. Its physical content is a constraint on a specified Euclidean return experiment and on the normalization of its leading response.

\paragraph{Reproducibility.}
The program \texttt{RD14\_Checks\_v1.py} checks the examples and the spectral formulas independently of the proofs.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.

\medskip
\begingroup
\fontsize{10pt}{11.8pt}\selectfont

\endgroup
\end{document}